\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=.97in,bottom=1in,headsep=.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor,enumitem}

\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},pdftitle={Invasion cycles with a fixed set of residents and one additional species}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\sgn}{\operatorname{sgn}}

\allowdisplaybreaks[2]
\begin{document}
\title[Invasion cycles with fixed residents]{Invasion cycles with a fixed set of residents and one additional species}
\author{Deposited by Josh Winters}
\date{31 December 2026}
\begin{abstract}
Consider communities consisting of the same resident species and one
additional species, which changes at each replacement. Can the
replacements cycle at fixed coefficients? On an oriented feeding
tree we characterize the orders possible in a self-limited
Lotka--Volterra system. Besides signs along paths, one needs a
matching of resident edges crossed more often than all edges
adjacent to it combined. The criterion follows by parametrizing
the inverse resident matrix and optimizing a product around the
cycle. Existence can be decided in linear time even when both the
order and the residents are unspecified. We cover unrestricted
growth and the requirement that every consumer depend on food.
We also give a terminating procedure for bounding the minimum
order length uniformly. We have not run this bounding procedure. In the general invasion graph of a tree at least four species must
change membership on any cycle.
\end{abstract}
\maketitle

\section{Which species change membership?}

Two predators share a resource. One additional species at a time
can change their abundances and hence which other species can
invade. Even if the residents always survive, pairwise replacement
tests have to agree on their response to every new species. Here
that constraint becomes a count of crossings in a tree.

Invasion graphs describe possible community changes and enter
criteria for permanence \cite{HS,SS}. Senge \cite{S} exhibited
cycles on feeding trees. Work on paths \cite{P} characterizes
the orientations permitting a cycle with arbitrary changes of
membership. We ask a different question on trees of arbitrary
branching. A set $R$ of residents stays present. Each community
has exactly one species besides $R$. No assumption fixes the
residents' abundances. In this setting a path never allows a
cycle, since a resident component on a path has at most two
outside neighbours.

Write $i\to j$ on the tree if $i$ eats $j$. The model is
\[
 \dot x_i=x_i r_i(x),\qquad
 r(x)=b-Mx,\qquad M=D-A,
\]
where $D$ is positive diagonal and $A_{ij}>0>A_{ji}$ on feeding
links, with all other entries zero. A community is a nonnegative
equilibrium. Its support is the set of its strictly positive
coordinates. A strict enlargement automatically passes the
departure test since it loses no species. A departure arrow between distinct communities
requires each species lost to have nonpositive rate at the target.
A strict arrow requires negative rates there and positive source
rates for all entrants. No other missing species is tested.
We seek a cycle of such arrows at one choice of coefficients.
A cycle visits distinct communities before returning, and every
nonconstant closed walk contains a cycle. The strict arrows here
give heteroclinic connections by the theory of Volterra--Lyapunov
stable systems \cite{A}. The cycle cannot attract a trajectory started with its entire
species pool present. In the free model $b$ is
unrestricted. In the obligate model $b_i\le0$ for every species
having prey anywhere in the tree.

\begin{theorem}\label{decision}
In either model the following questions have the same answer.
Does some $R$ admit a departure cycle on supports $R\cup\{i\}$
with $i\notin R$? Does some $R$ admit a strict one? The same
equivalence holds for prescribed $R$, and even for a prescribed
cyclic order of the additional species. With or without a prescribed
$R$, existence for some order is decidable in $O(n)$ operations
on a tree with $n$ vertices, using integers of $O(\log n)$ bits.
\end{theorem}

For an order fixed in advance the following explicit criterion
also describes how the directions matter. Let $i_1,\dots,i_k$ be
distinct species outside $R$, in cyclic order, $k\ge3$. Write
$i,j$ for any consecutive pair, including the return step.
\begin{enumerate}[label=(\roman*),leftmargin=2.1em]
\item Some component $T$ of the forest on $R$ must have a neighbour
$a_i$ of every $i$. Each $a_i$ is unique. In the obligate model
each consumer in $R$ and each consumer in the order must have
a prey in $R$.
\item Put $\tau_i=\sgn A_{i a_i}$ and $s_{uv}=\sgn A_{uv}$.
For a path let $\sigma(u,v)$ be the product of the successive
$s$'s read from $u$ to $v$, with empty product one. Require
\[
 \tau_i \sigma(a_i,a_j)\tau_j=1.
\]
\item Count the paths $a_i$ to $a_j$ traversing each edge $e$ of
$T$, counting both directions. A zero-length path contributes no crossings. Each direction occurs equally often.
Let $m_e$ be the count in one direction. For a matching $F$
write $\partial F$ for all edges outside $F$ sharing at least
one endpoint with it. Count each such edge once. Require
\begin{equation}\label{test}
 \sum_{e\in F}m_e>\sum_{e\in\partial F}m_e
 \quad\text{for some matching }F.
\end{equation}
\end{enumerate}

\begin{theorem}\label{order}
Conditions (i)--(iii) are necessary for a departure cycle in
the specified order and sufficient for a strict one. All
positive instances allow rational coefficients. Every ratio
$A_{ij}/(-A_{ji})$ on a feeding link may instead be prescribed
as an arbitrary positive real.
\end{theorem}

For example, take two adjacent residents with one private predator
and one private food each. Alternate sides, choosing the signs
required by (ii). On returning to a side after two steps one
must take the other species there. This gives a four-cycle.
The single resident edge has $m_e=2$ and no neighbours. Section~\ref{six}
will give an order requiring six additional species for its
specified residents.

\section{Eliminating the residents}

\subsection*{Dynamics in a fixed pool}
For clarity, use the original rates here, and let $C$ be the
positive diagonal row scaling with $CM$ having positive definite
symmetric part. On any pool the map $x\mapsto[x+\eta Cr(x)]_+$
is a contraction for small $\eta>0$, since
$\|I-\eta CM\|_2<1$ by expanding the squared norm on unit
vectors and clipping does not increase distance. Its fixed
point $z$ is the unique saturated equilibrium of that pool.
For positive initial abundances in the pool use
\[
 V(x)=\sum_i C_{ii}(x_i-z_i-z_i\log(x_i/z_i)),
\]
omitting the logarithmic term when $z_i=0$. Along solutions
\[
 \dot V=-(x-z)^\top CM(x-z)+(x-z)^\top C r(z)
 \le -c\|x-z\|^2
\]
for some $c>0$. Sublevel sets bound every coordinate above and
those with $z_i>0$ away from zero. Hence the trajectory exists
for all positive time and converges to $z$, since its squared
distance is integrable with bounded derivative.

On the union of a strict arrow the target is saturated. At the
source the block on its support is stable, since its Jacobian
is a negative positive-diagonal multiple of the corresponding
principal block of $M$ and admits a diagonal Lyapunov matrix.
The entrant block is diagonal with positive rates, with zero
block from resident deviations into entrant derivatives. Thus
the unstable space projects onto all entrant coordinates, and
the local unstable manifold has points with every species in
the union positive. They converge to the target. This gives the
heteroclinic interpretation of \cite{A}. On the full union of
a strict cycle each of its communities can be invaded. None is
the saturated equilibrium. The cycle therefore cannot attract a
trajectory starting with every species of this pool present.

\subsection*{Replacement inequalities}

Positive row scaling makes $A$ skew-symmetric by choosing the
multipliers successively from any root. The same operation can
restore arbitrary ratios at the end. Every principal matrix
then has positive definite symmetric part. Use these scaled
coordinates throughout the elimination. Elimination of any
principal block preserves this property, by extending a test
vector to make the eliminated rows vanish. In particular support
solutions are unique. Two communities cannot both be saturated
on their union, meaning that missing species there have
nonpositive rates. Otherwise for their difference $z=x-y$
we have $z^\top(r(x)-r(y))\ge0$, whereas $-z^\top Mz<0$.
This excludes cycles of length two.

Let $H=M_{RR}^{-1}$ and $y=Hb_R$, allowing $y$ to have either
sign. Eliminating the resident rows gives rates $q-Ex$ on the
additional species, with $x$ now restricted to those coordinates,
\[
 q=b_{\bar R}+A_{\bar R R}y,\qquad
 E=M_{\bar R\bar R}+A_{\bar R R}H A_{\bar R R}^{\top}.
\]
Only the species in the order are needed in $\bar R$.
At community $i$ the extra abundance is $q_i/E_{ii}$, so $q_i>0$.
The departure test at $j$ reads
\begin{equation}\label{gain}
 q_i\le g_{ij}q_j,\qquad g_{ij}=E_{ij}/E_{jj}.
\end{equation}
Consequently every $E_{ij}$ in the order must be positive.

Contract the resident components. Adjacent species in the order
must be linked directly or through a single contracted component,
since otherwise $E_{ij}=0$. The minimal subtree spanning the
ordered species has no ordered species in its interior. Such a
vertex would separate two others even though the rest of the cycle
connects them without it. There are no edges between contracted
components. Thus for $k\ge3$ the subtree is a star with centre
one contracted component $T$. In particular
\[
 E_{ij}=A_{i a_i}H_{a_i a_j}A_{j a_j},\qquad
 E_{jj}>A_{j a_j}^2 H_{a_j a_j}.
\]
Other components contribute only nonnegative diagonal terms,
since each touches a given species at most once.
An obligate consumer must have food whenever present. A resident
consumer with no food in $R$ would have to eat every additional
species. That consumer must lie in $T$, since two different common
components would form a loop with two additional species.
All $a_i$ would then coincide, making $\prod g_{ij}<1$
by the last display and contradicting \eqref{gain}.

We need the magnitudes as well as the signs of the inverse entries.
Tree inverses have a substantial literature, for example
\cite{N}. We include the parametrization used here.

\begin{lemma}\label{shares}
Put $h_u=H_{uu}$. On $T$ there are edge parameters $p_e>0$
with $\sum_{e\ni u}p_e<1$ at every vertex, such that
\begin{equation}\label{inverse}
 \frac{H_{uv}}{\sqrt{h_u h_v}}
 =\sigma(u,v)\prod_{e\in [u,v]}\sqrt{\frac{p_e}{1-p_e}},
\end{equation}
where $[u,v]$ denotes the path edges. Conversely every such
choice occurs with all $h_u=1$.
\end{lemma}
\begin{proof}
Scale the resident block on both sides by
$\operatorname{diag}(\sqrt{h_u})$ to make its inverse diagonal
equal to one. Write $d_u$ for the scaled damping and $w_e$
for the scaled unsigned interaction. Removing edge $uv$ and
eliminating the $u$ side down to $u$ gives a diagonal
\[
 B_{u|v}=d_u+\sum_{z\sim u,\ z\ne v} w_{uz}^2/B_{z|u}.
\]
Keeping both endpoints and inverting the resulting two by two
matrix gives $B_{u|v}=B_{v|u}=B$, since both inverse diagonals
are one. Thus $B^2+w_e^2=B$. Put $p_e=1-B=w_e^2/B$.
Elimination to $u$ alone gives $1=d_u+\sum_{e\ni u}p_e$.
In a column of the inverse with source $v$, the value at $u$
is $s_{uz}w_{uz}/B_{u|z}$ times that at its next vertex $z$
towards $v$. This proves \eqref{inverse}.
Conversely use $d_u=1-\sum_{e\ni u}p_e$ and
$w_e=\sqrt{p_e(1-p_e)}$. The recursion starting at leaves
returns $B_{u|v}=1-p_{uv}$ in both directions and gives the
claimed inverse.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{order}]
The sign test follows from Lemma~\ref{shares}. Multiplying
\eqref{gain} cancels the $q$'s and bounds the product strictly by
\begin{equation}\label{odds}
 1\le\prod g_{ij}<\prod_e\left(\frac{p_e}{1-p_e}\right)^{m_e}.
\end{equation}
Indeed the attachment magnitudes and the square roots of the $h$'s
cancel. Put $l_e=\log(p_e/(1-p_e))$. For $t>0$ the set
$F_t=\{e:l_e>t\}$ is a matching. Each edge in $\partial F_t$
has $l_e<-t$, since the shares of adjacent edges sum to less
than one. Integrating the weight difference between
$\{l_e>t\}$ and $\{l_e<-t\}$ over positive $t$ gives
$\sum m_e l_e>0$. Some $F_t$ must satisfy \eqref{test}.

Conversely choose a matching as in \eqref{test}. Give its edges
share $1-n\epsilon$, give $\partial F$ share $\epsilon$,
and give every other edge share $1/(2n)$. For small positive
$\epsilon$ all incident sums are below one. The logarithm of
the right side of \eqref{odds} is the positive difference in
\eqref{test} times $\log(1/\epsilon)$ plus a bounded term.
Realize these shares by the lemma. Take unit magnitudes on
attachments to $T$, small magnitudes on attachments to other
resident components, and positive damping sufficiently small
on the extra species. All other resident blocks may be fixed
arbitrarily with the required signs and skew symmetry.
Now $\prod g_{ij}>1$. Setting $q_i/q_j$ equal to $g_{ij}$
divided by the geometric mean of all gains gives consistent
strict inequalities. Entry follows from strict departure.
On each pair the positive determinant gives
$E_{ji}E_{ij}<E_{ii}E_{jj}$, hence
$q_j>E_{ji}q_i/E_{ii}$, also immediate if $E_{ji}\le0$.

Choose $y>0$ on $R$ with coordinates $L^{h(v)}$ where positive integer
heights increase strictly from consumer to food on the whole tree.
Choose $L$ sufficiently large. Put $b_R=M_{RR}y$ and
$b_{\bar R}=q-A_{\bar R R}y$. In the obligate case a food term
dominates at every resident consumer. For an additional consumer,
its highest food in $R$ can be made higher than every resident
predator by using heights on the entire oriented tree. Since the
food has positive height, its input grows without bound with $L$,
so the intercept is negative even for the chosen fixed $q$. Basal intercepts are positive.
Scale all $q$'s down together if necessary, updating the extra
intercepts. The actual resident vector at community $i$ is
$y+H A_{Ri}q_i/E_{ii}$ and is positive for sufficiently small
scale. Unused vertices can stay absent with intercepts of the
desired signs. All tests are strict and depend continuously on
the data, so rational approximation suffices.
\end{proof}

\subsection*{When interaction strengths are known}
For fixed $D,A$ compute $E$ after skew scaling, or equivalently
use $E=M_{\bar R\bar R}-A_{\bar R R}H A_{R\bar R}$ in the
original units. Row factors $c_i$ multiply each $g_{ij}$
by $c_i/c_j$ and cancel around the order. Under (i), some $b$ gives a
departure cycle exactly when all $E_{ij}>0$ along the order
and $\prod g_{ij}\ge1$. For strict cycles require the product
strictly above one. Necessity follows from \eqref{gain}. For
sufficiency use the same normalized ratios, allowing a geometric
mean of one for departure, and then the same height and scaling
construction. No magnitude adjustment is needed.

An immediate necessary test on the original coefficients is
\[
 \prod_{uv\in T}
 \left(\frac{-A_{uv}A_{vu}}{D_{uu}D_{vv}}\right)^{m_{uv}}>1,
\]
where the product runs over undirected edges. Indeed the ratio
is invariant under both scalings. In the normalization of
Lemma~\ref{shares} it is at least $w_{uv}^2/(B_{u|v}B_{v|u})$,
which equals $p_{uv}/(1-p_{uv})$. Use \eqref{odds}.

\subsection*{A certificate of failure}
Place $m_e$ copies of each edge on each side of a bipartite graph.
Join left and right copies of distinct incident edges. Then
\eqref{test} fails exactly when these copies can be paired by
a perfect matching. Indeed a violating matching $F$ in the tree
would give more left copies than neighbours. Conversely if a
perfect matching fails to exist, Hall's theorem gives a deficient
set of left copies. Enlarge it to include all copies of the
represented edges $X$ without enlarging its neighbours. Let
$N(X)$ denote all edges adjacent to an edge of $X$, possibly
themselves in $X$. Then $m(X)>m(N(X))$, writing $m$ for
total weight. Now $F=X\setminus N(X)$ is a matching and
$\partial F\subseteq N(X)\setminus X$, giving \eqref{test}.

For a specified order one may compute the counts by adding one
at each endpoint of each path and subtracting two at its lowest
common ancestor, then summing up the rooted tree and halving the
edge totals. Component labels give (i) by scanning adjacency
lists. Root path products and depths give (ii) by splitting at
the same ancestors, multiplying by $-1$ for each reversed edge.
Linear preprocessing and constant time per ancestor query suffice
\cite{B}. To maximize the difference in \eqref{test}, record
at each vertex whether it is matched to its parent, to a child,
or unmatched. Each edge contributes $m_e$ if selected, $-m_e$
if unselected with a matched endpoint, and zero otherwise.
When processing children successively one bit records whether a
child edge has been taken. Maximizing the sum with these states
costs linear time once the counts are known.

The matching advantage controls the strength of the feedback.
For an order passing (i) and (ii) let $W$ be the maximum left
side minus right side of \eqref{test}, allowing the empty matching.

\begin{corollary}\label{quant}
Suppose $D_{uu}H_{uu}\ge\delta$ on $T$, where $0<\delta<1$.
Then
\[
 \prod g_{ij} <
 \max\{1,(1-\delta)/\delta\}^{W}.
\]
In particular a cycle requires an edge with $p_e>1/2$, hence
$D_{uu}H_{uu}<1/2$ at both its endpoints.
For $W>0$ the logarithm of the supremum of the gain product
subject to this constraint is $W\log(1/\delta)+O(1)$ as
$\delta$ tends to zero at fixed tree and order.
\end{corollary}
\begin{proof}
The normalized damping in Lemma~\ref{shares} is $D_{uu}H_{uu}$,
invariant under positive row scaling. Hence every $p_e\le1-\delta$.
The integrand in the proof of Theorem~\ref{order} is at most $W$
and is nonpositive above $\max\{0,\log((1-\delta)/\delta)\}$.
Use the strict upper bound in \eqref{odds}, which holds without
assuming a cycle. For sharpness take the maximizing matching and
$\epsilon=\delta$ in the construction. At matched vertices the
remaining damping is at least $\delta$ and elsewhere it is at
least $1/2$ for sufficiently small $\delta$. The gain product
approaches the product of odds by reducing the extra dampings
and the attachments to other components.
\end{proof}

\section{A minimum number of changing species}

\begin{corollary}\label{minimum}
In a feeding forest at least four species change membership
on every departure cycle, even allowing simultaneous arrivals
and losses. Four suffice for strict cycles.
\end{corollary}
\begin{proof}
Restrict to a component with changes, discarding stationary
steps. Extract a simple cycle from the resulting closed walk. Take $R$ to be the species always present and discard
species never present. No arrow on the cycle can have union equal
to the entire remaining pool. Its target would be saturated on
that pool, so no outgoing arrow would be possible by uniqueness
on the next union. Nor can an arrow shrink support strictly, by
the same uniqueness. The support $R$ alone could have no predecessor. A support
lacking at most one varying species could have no successor,
since an addition would fill the union. With at most three
varying species this leaves exactly three, one per support. A simple cycle must use all
three. Every edge of their minimal connecting tree inside $T$
then has $m_e=1$. Moreover $\prod \sigma(a_i,a_j)=1$ by (ii),
so that tree has an even number of edges, each taken once in
each direction with opposite signs.

For unit counts a strict matching advantage on a connected tree
requires a perfect matching. Ignore matching edges of count zero,
since removing them can only help. Each component induced by
matched vertices with $r$ matching edges contains $r-1$ other
edges and, unless it fills the tree, has at least one boundary
edge to an unmatched vertex. The boundary edges so charged are
distinct. But a tree of even size in edges has odd vertex count
and cannot have a perfect matching. This proves the lower bound.
The two-resident example attains it in the free model. To make
a resident with only private food depend on a permanent resource,
give each resident an additional permanent basal prey.
The same matching and signs then satisfy (i)--(iii).
\end{proof}

\section{Searching without a prescribed order}

We give a linear algorithm using only the directions of the links.
It is useful first to allow $R$ to be prescribed. Reject any
unfed resident consumer in the obligate model. Process each
component $T$ of $R$ separately. At vertex $v$ list the available
signs $\tau_i$ of potential additional species attached there.
Omit any consumer with no prey in $R$ in the obligate model.
The list needs only two bits.

Fix a matching for the moment. Give a resident edge score $1$
in the matching, $-1$ in its boundary and zero otherwise.
A walk carries a sign $s\in\{+1,-1\}$ at each visit. Traversing
$uv$ changes it to $s\,s_{uv}$. An immediate reversal at $v$
is allowed only if the sign there is available at $v$. This
rule also applies at the closing visit of a closed walk. The
score is the sum over traversals.

\begin{lemma}\label{walk}
An order as in Theorem~\ref{order} exists exactly when some
matching admits a nonempty closed walk returning with its starting sign
and having positive score.
\end{lemma}
\begin{proof}
Concatenate the paths in (ii), starting with the sign of the
first species. Reversals are possible only at attachments with
the required sign. Zero-length paths join identical signs.
The total score equals twice the difference in \eqref{test}.
Conversely a nonempty closed walk in a tree must reverse. At
each reversal select a species with its sign. Between reversals
the walk follows the unique simple path and satisfies (ii).
This gives a closed list, possibly repeating species. Split
at repeated species, retaining a positive-score part until the
list is simple. Path scores add under each split. A single
species gives zero score. For two species the path length
must be even to satisfy (ii) both ways. Pair its successive edges.
Each pair scores at most zero since a matched edge has an
unmatched neighbour in the pair. Thus the retained list has at
least three species and meets (iii).
\end{proof}

\begin{lemma}\label{visits}
A shortest positive closed walk for a fixed matching uses each
directed edge at most once with each starting sign. At any
vertex it has at most three visits of a particular sign.
\end{lemma}
\begin{proof}
A repeated directed traversal with identical sign allows splitting
just before those traversals. The two closing turns are permitted
and at least one shorter part has positive score.
At $j$ visits with the same vertex and sign the incoming edges
are therefore distinct, as are the outgoing ones. Swapping the
outgoing continuations of two visits splits the walk in two.
At most $j$ unordered pairs could make an illegal reversal, since
each incoming edge occurs at most once among the outgoing ones.
When $j\ge4$ there are more pairs than this, giving a shorter
positive walk.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{decision}]
Root the tree. On each edge record a subset of the four possible
directed traversals with sign, a matching bit and the matched
status of both endpoints. Forbid taking a matched edge without
both endpoints matched, and require at each vertex the number of
incident matching edges to equal its status bit. For each sign at
each vertex, require the same count of arrivals and departures,
at most three. Pair them in any bijection respecting the reversal
rule. Thus all selected traversals decompose into closed walks.
A positive sum yields a positive walk. Conversely
Lemma~\ref{visits} ensures these bounds suffice.

\smallskip\noindent\emph{Prescribed residents.}
Let $B_v(p)$ be the best score below $v$ for parent edge
record $p$, excluding the score of that edge. Reject incompatible
endpoint bits. Use a dummy empty record offering no sign at the root, trying both
root statuses. For each fixed $p$ process the children successively
with local state
\[
 z=(h,(a_s,b_s,c_s,f_s)_{s=\pm1}).
\]
Here $h$ counts incident matching edges already read. At sign $s$,
$a_s,b_s$ count arrivals and departures, $c_s$ records whether
some one edge has both at $s$, and $f_s$ records sign availability.
Initialize using the parent edge, including any offer of a sign
from that edge in the variable-resident calculation below.
When reading a child record $q$, update the counters by addition
and the flags by disjunction, using the signs at $v$. Write
$U(z,q)$ for this update. Discard counts exceeding the matched
status or the visit bound as appropriate.

Initialize the table $L$ to zero at the initial state and
$-\infty$ elsewhere. For each child $w$ replace it by
\[
 L'(z')=\max_{z,q:\ U(z,q)=z'}
 \{L(z)+B_w(q)+C(q)\},
\]
where $q$ agrees with the status of $v$ and $C(q)$ is the
number of traversals times the edge score. The invariant is
the maximum contribution of the processed child subtrees,
including their attaching edges, subject to exactly the recorded
local data. The recurrence holds because disjoint child subtrees
can be chosen independently given these edge records.

After the last child, take the maximum over states with $h$
equal to the matched status, $a_s=b_s$ and
\[
 (a_s=1\text{ and }c_s=1)\ \Longrightarrow\ f_s=1.
\]
These conditions give exactly the required bijections. For
at least two arrivals of a sign, the forbidden pairs form
a partial matching since the traversals use distinct incoming
and distinct outgoing edges for that sign. Complete the
partial matching to a bijection and cyclically shift the images.
This proves the formula for $B_v$ including at leaves. Each
edge has equal numbers of traversals in both directions by
the cut it defines, so the sign subsets have just six possibilities
including the empty one. The state count is bounded independently
of degree and $n$. Scores are $O(n)$. Retaining maximizing choices
allows recovery of a walk, and hence an order.

For a fixed parent record there are at most
$2(4^2\,2^2)^2=8192$ counter and flag states before pruning.
There are at most $6\cdot 2^3=48$ edge records. In the two-resident
example take the sole edge into the matching, using both signs in
each direction. At either end the unique arrival of each sign must
reverse and both signs are offered. Crossing twice flips the sign,
so following the pairings visits the four distinct signed sites
before closing. The score is four.

\smallskip\noindent\emph{Variable residents.}
If $R$ is free to vary, run the same calculation on the entire
tree. At a vertex $v$ use as available signs only those supplied by
incident edges with no traversals. Such a neighbour $i$ offers
$\sgn A_{iv}$. In the obligate model an edge on which $v$ eats $i$
can offer this sign only if $v$ has at least two prey in the
original tree. Any actual cycle satisfies these conditions,
since $v$ must have a permanent prey if it eats the occasional
species $i$. Extend the matching by leaving other vertices
unmatched. Scores of the used edges are unchanged.
Shortening as in Lemma~\ref{visits} can only enlarge the set
of unused edges, so the visit bounds still suffice.

For sufficiency keep a positive walk from the decomposition.
A sign offered before discarding the other walks remains available.
Use its traversed subtree as the initial residents, retaining
only matching edges within it. This cannot lower the score.
For each required sign at each vertex choose one unused
neighbour as the additional species. The branches selected in
this way are disjoint by the tree property. In the obligate
model any resident consumer still needing food can be given
a permanent prey in an unselected branch, since at most one
prey neighbour per vertex was chosen as an additional species
and the degree test left another, possibly already in the traversed subtree. Give any additional consumer
lacking resident food a permanent prey in its own outer branch.
In both operations include all descendants reached by following
feeding arrows from the new prey. These paths cannot go back
through their incoming edge. They avoid all chosen additional
species and furnish food for every new consumer. All added edges have
zero crossing count. A permanent prey branch at a traversed
vertex enlarges the component. One attached to an additional
species forms a separate resident component. This gives
a valid $R$ with the same paths and available signs.
Lemma~\ref{walk} and Theorem~\ref{order} apply. Computing the
available bits for unused edges during the child updates
preserves the linear bound.
\end{proof}

\section{A uniform bound on order length}\label{finite}

For a prescribed $R$, mark each vertex of a resident component
with its available signs. This leaves an oriented tree with a
subset of $\{+,-\}$ at each vertex. Call it positive if it has a
positive walk as in Lemma~\ref{walk}. At most one representative
of each sign is needed at a vertex. Indeed the reverse construction
in the lemma can always use the same representative before
splitting the list. A species outside the component attaches at
most once.

\begin{theorem}\label{bound}
Positive marked trees have a finite list of patterns for the
embedding order below. The procedure in the proof terminates and
outputs such a list and an absolute bound on the minimum length
of a cycle with one additional species whenever one exists.
This holds even for prescribed residents and in both growth models.
It permits a new choice of coefficients and order. It gives no
bound for the length needed at given coefficients.
\end{theorem}
\begin{proof}
Use the following order on marked trees. Embed a tree by internally
disjoint paths meeting only at common ends, requiring that each image mark
contain the corresponding pattern mark. Require each path to have odd length and the
sign of the replaced edge. Reading from the other end reverses
both signs. These embeddings compose. This is a well-quasi-order.
Indeed root each tree arbitrarily and colour each vertex by its
mark, depth parity and sign product from the root. Kruskal's
labelled tree theorem \cite{K} gives a homeomorphic embedding
respecting colours and descent from an earlier to a later member
of every infinite sequence. The two extra colours give the
length parity and sign along each path.

Positivity passes upwards without increasing the number of
additional species. Lift a successful list of signed sites to
their images. On each expanded link in the matching take edges
in positions $1,3,\ldots,2r+1$. Their total score including
intervening penalties is one. On a link in its boundary take
positions $2,4,\ldots,2r$, giving total score minus one,
including when $r=0$ by the incident matched endpoint.
On every other link take nothing. The result is a matching,
and every lifted path has its original score. Thus finitely
many positive marked trees suffice as patterns. Otherwise one
could successively choose positive trees avoiding all earlier ones.

We give details of effectivity because a well-quasi-order alone
does not supply a stopping test. For any finite proposed list
of positive patterns, one can decide whether a positive marked
tree avoiding all of them exists.

Build rooted trees by starting with single marked vertices and
attaching completed child trees one at a time to a root, specifying
the edge sign. Avoidance of one fixed pattern is tested with
finitely many states. Try every rooting of the pattern. For
each pattern vertex record which subsets of its child branches
can be embedded below the current root with that vertex placed
there, subject to the same containment test. An attached child can take at
most one new branch. For this test also store, for each rooted
pattern subtree, the possible parities and signs of a downward
path to its embedded root, including the empty path. These data
update by extending paths by the attaching edge or by using
a full subset at the current root. Propagate a bit for finding
a complete embedding anywhere. Trying all rootings suffices
when the highest point of the embedded subtree is the image of a
pattern vertex. If it is internal to a representing path, split
that pattern edge at a new root with unrestricted mark. Try the
two nonempty downward paths in distinct branches, with lengths
of opposite parity and product signs giving the required sign
when the first is read backwards. This too uses finitely many
states. Take the product of these tests for the proposed list.

More explicitly, a leaf permits the empty child subset at each
mark-compatible site. On attachment, keep each old subset and
also try adding one still missing child whose required path pair is
attainable in the new branch. Prefixing an edge of sign $s$ maps
a parity and sign pair $(p,t)$ to $(1-p,st)$. Union the extended
pairs with existing ones and add $(0,1)$ for each newly completed
site. The two requests at a split root use the same subset rule,
so they cannot use the same branch.

These avoidance states are deterministic, retaining all possible
subset and path data. Combine them with the nondeterministic
local choices of
Theorem~\ref{decision}, using the marks for the available
signs. Lemma~\ref{visits} ensures completeness with bounded counts. Keep each possible state transition separately, giving
it just the score contributed by the new edge. The parent
edge data can be guessed and checked on attachment. Final local
checks have zero cost. This gives a finite collection of rules
\[
 (a_1,\ldots,a_t)\longrightarrow a
 \quad\text{of integer weight }w,\qquad t\in\{0,1,2\}.
\]
The weight of a derivation is the sum of its rule weights.
An accepting derivation of positive weight is precisely what
is sought. Discard states and rules occurring in no accepting
derivation, ignoring weights, by first marking states attainable
from leaves and then tracing usable rules back from accepting
states. Test feasibility over the reals of
\[
 z_a\ge w+\sum_{j=1}^t z_{a_j}\quad\text{for every rule},
 \qquad z_a\le0\quad\text{at accepting states}.
\]
Feasibility excludes positive acceptance by induction. Conversely
if there is no positive acceptance, each retained state has
bounded attainable weights. Inserting arbitrarily large ones
in a fixed accepting context would contradict the assumption.
The integer maxima therefore exist and satisfy all inequalities,
since child derivations can be chosen independently. This proves
the stopping test by linear feasibility.

Start with the empty list. Whenever the test gives a positive
tree outside the list, find one by enumeration and append it.
The well-quasi-order proves termination. Twice the largest
number of vertices in a listed pattern bounds the required order length by the two signs
per vertex and the lifting argument. This procedure is a
terminating algorithm without a runtime estimate here. We have
not run it. The next example gives a lower bound of six for prescribed
residents. It does not settle whether more than four are ever
required when the residents too may be chosen.
\end{proof}

\section{Six species required for prescribed residents}\label{six}

Take residents $0,\dots,4$ with links
$0\to1$, $2\to1$, $3\to2$, $4\to3$. Attach six leaves with
the data
\[
\begin{array}{c|rrrrrr}
 i&A&B&C&D&E&F\\\hline
 a_i&1&0&4&3&4&0\\
 \tau_i&+&-&+&+&-&+
\end{array}
\]
Here capital letters in a list denote species.
Each consumer has resident food. The order $ABCDEF$ has crossing
counts $(2,1,1,2)$ along the chain. Its two end edges form a
matching of weight four with neighbours of total weight two.
For a direct check of signs, the possible successors from (ii)
alone are
\[
\begin{array}{c|cccccc}
 &A&B&C&D&E&F\\\hline
 &BDE&C&ABD&ABE&F&ADE
\end{array}
\]
after deleting self transitions. For clarity the sign test also allows the pairs $AD,BC,EF$
and the triples $ABC,AEF,BCD,DEF$. All are too short. In
a longer order $B,C$ must occur together and consecutively,
as must $E,F$, because $B$ can only go to $C$ and only $B$
can precede $C$, and similarly for $E,F$. Omitting $A$ or
$D$ leaves no way to join both blocks in a cycle with the
remaining singleton. Thus there is no order of length five. The four of length four, up to rotation, are
$ABCD$, $ADBC$, $ADEF$ and $AEFD$. Their counts are either
$(1,1,1,1)$ or $(1,2,2,1)$. The first fails by the perfect
matching argument. In the second, a single edge never outweighs
its neighbours and each pair of nonadjacent edges has weight
at most three against at least three. By Corollary~\ref{minimum}
the minimum with these prescribed residents and exactly one
leaf present at a time is six.

There is a second sign-compatible order of length six, $AEFDBC$.
Its counts $(2,3,3,2)$ fail \eqref{test}. A matching containing
both end edges scores $4-6$, either remaining two-edge matching
scores zero and a single edge never suffices.

For the successful order use unit skew interaction magnitudes,
damping $1/5$ on residents and $1/100$ on leaves. In the order
of residents followed by $A$ through $F$ take
\[
 10b=(-144,212,-60,-24,-68,-159,83,-56,-79,63,-76).
\]
Thus every consumer has negative growth in isolation.
Here $y=(8,16,10,8,6)$ and $10q=(1,3,4,1,3,4)$.
Direct substitution gives minimum positive abundance, minimum
entry rate and minimum magnitude of a loss rate respectively
\[
 \frac{4940}{29373},\qquad
 \frac{39367}{293730},\qquad
 \frac{417}{48955}.
\]

Other introductions can lead away from this sequence. For example
$D$ invades the community with $A$ at rate $1872/34345$ and
conversely. With both present and the other leaves absent they
each have abundance $130/263$. In the full pool all eleven
species coexist. The equilibrium vector multiplied by $250763$
is
\[
 \begin{split}
 (&1993454,3987308,2507630,1981204,1491928,\\
  &17630,8787890,8765520,17630,8787890,8765520).
 \end{split}
\]
Thus the order describes one possible route of sequential
introductions with losses completed between steps.

The specified residents matter. With residents $3,4$ alone
the free model admits the order $C,D,E,2$, by the single-edge
test. In the obligate model resident $3$ would then lack resident
food.

The calculation asks what the interaction map permits when
strengths may be chosen. Inferring a cycle in a particular
ecosystem requires evidence about its rates and feasible
communities. An open structural question is how to extend the
test when more than one species outside the permanent set can
be present at the same time.

\section*{Research disclosure}
This work is entirely AI-generated. No human authorship or understanding is claimed.
Josh Winters accepts responsibility for the deposit. Claude Opus 5.6 and Gemini Carbon reviewed a later draft.

OpenAI Codex developed the arguments and prepared the manuscript.
The proofs are analytic. A small search helped find the last
example. The search is unnecessary for its proof.
Claude Opus 5.6 and Fable 5.2 reviewed a draft and suggested
extensions, including the quantitative bounds and the pairing
certificate. No independent human review is claimed.

\end{document}